%% file: main.tex
\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,array,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\codeurl}{https://github.com/Nth-Research-Collective/research/tree/main/projects/foss-half-load-asymptotics}
\allowdisplaybreaks[2]

\title{At two-server half load, a \texorpdfstring{$cx^{-2}$}{cx^-2} service tail gives a
\texorpdfstring{$3c^2x^{-2}\log x$}{3c^2 x^-2 log x} waiting-time tail}
\author{Ian D'Ambrosio\\Nth Research Collective}
\date{December 2026}
\hypersetup{pdftitle={At two-server half load, a cx^-2 service tail gives a 3c^2 x^-2 log x waiting-time tail},pdfauthor={Ian D'Ambrosio}}

\begin{document}
\maketitle
\begin{abstract}
In a half-loaded two-server FCFS queue with unit mean interarrival gaps, unit mean service times, service tail $cx^{-2}(1+o(1))$, and a lighter gap tail, the stationary waiting-time tail satisfies $\PP(D>x)\sim 3c^2x^{-2}\log x$.
More generally, we derive exact stationary waiting-time tail equivalents for every fixed server count $s\ge 1$, every stable offered load $\rho\in(0,s)$, and every regularly varying service tail of index $-\alpha$ with $\alpha>1$ and arbitrary slow variation (assuming a lighter gap tail at integer loads).
Of these, the single-server case is classical (Pakes, Veraverbeke) and the noninteger-load two-server cases are known (Foss and Korshunov).
At integer load $\rho=k$, a transition occurs at $\alpha=1+1/(s-k)$: critical-queue excursions alone determine the tail below it, bounded-age fluid blockages determine it above when $s-k\ge2$, and for $s-k=1$ the equivalent above it keeps both their term and the critical-queue term.
At the transition two distinct age ranges can both contribute to the leading constant (yielding $c^2$ and $2c^2$ in the quadratic two-server case).
This covers the half-loaded two-server setting posed by Foss in 2009, for regularly varying service tails with every $\alpha>1$, under an added condition that Foss does not impose: the gap tail is lighter than the service tail.
The proof separates services with ages comparable to the delay from older services that leave a critical queue behind them, and the full main theorem is formalized in Lean~4.
\end{abstract}

\section{The half-load result and its extension}
In a first-come, first-served (FCFS) queue with two unit-speed servers, half load means that one server can
handle the average input but has no spare capacity. Foss \cite[Section 1.3(i)]{Foss} asked in 2009 for an exact
stationary waiting-time tail in this setting, at least for one subexponential service law. Every answer given here
assumes in addition that the gap tail is lighter than the service tail; Foss does not impose this condition. Foss and Korshunov
\cite{FK06} found exact equivalents away from half load, and \cite{FK12} established order bounds for general
server counts at noninteger load. Blanchet and Murthy \cite[Theorem 1]{BM} proved order bounds at half load for
exponents above two and for pure powers below two; their theorem omits exponent two, general slow variation
below two, explicit constants, and larger server counts. Here we evaluate the exact waiting-time tail equivalent across all
fixed server counts $s\ge 1$, all stable loads $\rho\in(0,s)$, and all regularly varying service tails with
$\alpha>1$, including the $\alpha=2$ boundary where two age ranges contribute to the constant. At integer loads we
assume that the gap tail is lighter than the service tail. The single-server case $s=1$ is classical
\cite{Pakes,Veraverbeke}, and the noninteger two-server cases are known \cite[Theorems~1 and~2]{FK06}.

Use the mean interarrival time as the time unit. There are $s\ge1$ identical unit-speed servers.
The interarrival gaps and service times form independent i.i.d. sequences of nonnegative random variables.
Let $A$ be a generic gap and $B$ a generic service time, with
\[
 \E A=1,\qquad \rho=\E B\in(0,s),\qquad
 F(x)=\PP(B>x)=x^{-\alpha}\ell(x),\qquad \alpha>1.
\]
Here $\ell$ is slowly varying. At integer load $\rho=k$ assume $\PP(A>x)=o(F(x))$.
No gap-tail assumption is required at noninteger load. Let $D$ be the stationary waiting time at an arrival.
Put $\beta=\alpha-1$ and $H(x)=xF(x)$.

At integer load write $d=\min(\alpha,2)$ and set
\begin{equation}\label{eq:time-scale}
 V(x)=\E[(B-kA)^2\ind_{\{|B-kA|\le x\}}],\qquad
 T=T(x)=\begin{cases}1/F(x),&\alpha<2,\\ x^2/V(x),&\alpha\ge2.\end{cases}
\end{equation}
Let $M$ be the supremum on $[0,1]$ of standard Brownian motion if $\alpha\ge2$.
Otherwise let $M$ be the supremum of the mean-zero spectrally positive $\alpha$-stable process
with L\'evy measure $\alpha z^{-1-\alpha}\,dz$ on $z>0$.

\begin{theorem}[Half load]\label{thm:half}
Suppose $s=2$ and $\rho=1$. Then
\[
 \PP(D>x)\sim
 \begin{cases}
  \dfrac{\E M^{\alpha\beta}}{\beta}H(T), &1<\alpha<2,\\[4pt]
  F(x)\displaystyle\int_x^T uF(u)\,du+H(T), &\alpha=2,\\[5pt]
  \left(\dfrac{1}{\beta(\beta-1)}+\dfrac{1}{\beta^2}\right)H(x)^2
  +\dfrac{\E M^{2\beta}}{\beta}H(T), &\alpha>2.
 \end{cases}
\]
In particular, if $F(x)\sim cx^{-2}$ for $0<c<\infty$, then
\begin{equation}\label{eq:quadratic}
 \PP(D>x)\sim 3c^2x^{-2}\log x.
\end{equation}
\end{theorem}

The two terms at exponent two give $c^2$ and $2c^2$ in units of $x^{-2}\log x$.
The first comes from service ages between $x$ and the critical time scale $T$.
The second comes from service ages of order $T$. The boundary does not require a finite service variance.

\subsection{The fluid coefficient}
For $t>0$ and a sorted nonnegative vector $w=(w_1,\ldots,w_s)$, solve
\begin{equation}\label{eq:fluid}
 \sum_{i=1}^s(y-w_i)_+=\rho t,\qquad
 \Phi_t(w)_i=\max(w_i,y,t)-t.
\end{equation}
The positive right side gives a unique $y$. Time consumes $t$ units from each coordinate, with a floor at zero.
Ordinary input raises the smaller coordinates together until it supplies $\rho t$ units of work.
For example, if $s=3$, $\rho=5/2$, $w=(0,0,4)$ and $t=2$, then $y=5/2$ and $\Phi_t(w)=(1/2,1/2,2)$.

At a specified jump, add the job size to a least coordinate and sort. For $a_1>\cdots>a_j>0$ and $z_i>0$,
start empty at time $-a_1$ and add jobs of size $z_i$ at time $-a_i$. Use $\Phi_t$ between jumps and from the last jump to time zero.
Let $f_j(a,z)$ be the final minimum. Define
\begin{equation}\label{eq:fluid-coeff}
 C_j=\int_{a_1>\cdots>a_j>0,\ z_i>0}
       \ind_{\{f_j(a,z)>1\}}\prod_{i=1}^j da_i\,\alpha z_i^{-1-\alpha}dz_i .
\end{equation}
There is no factorial in this integral because the ages are ordered.

\begin{theorem}[All fixed server counts]\label{thm:general}
At noninteger load put $m=s-\lfloor\rho\rfloor$. Then $\PP(D>x)\sim C_m H(x)^m$.

At integer load $\rho=k$, put $m=s-k$, $p=m\beta$ and $b_m=1/((m-1)!\beta^{m-1})$.
For the terms that are used, define
\begin{equation}\label{eq:critical-coeff}
 J=\frac{b_m}{p}\E[(M/k)^{dp}]H(T)^m,
 \qquad I=b_mF(kx)\int_x^T H(u)^m\,du.
\end{equation}
Then
\begin{equation}\label{eq:general-equivalent}
 \PP(D>x)\sim
 \begin{cases}
   J, & p<1,\\
   I+\ind_{\{m=1\}}J, & p=1,\\
   C_{m+1}H(x)^{m+1}+\ind_{\{m=1\}}J, & p>1.
 \end{cases}
\end{equation}
Every constant used is positive and finite. Omit unused terms before evaluating their constants.
\end{theorem}

At noninteger load, Foss and Korshunov \cite[Remark after Theorem~7.2]{FK12} had already written that, for a
regularly varying service tail, an exact equivalent of this form (a positive finite constant times $H(x)^m$)
``seems to be correct''. They did not prove it and gave a hint for a plausible proof.
Theorem~\ref{thm:general} proves this equivalent and gives the constant $C_m$.

For a family of examples, take $A$ uniform on $[1/2,3/2]$ and $B=\rho(\alpha-1)Y/\alpha$ independently.
Here $\PP(Y>u)=u^{-\alpha}$ for $u\ge1$, with $Y\ge1$.
Then $\E B=\rho$, and the gap tail is eventually zero for every load in the theorem.

\paragraph{Related results.}
The noninteger two-server cases recover the equivalents in \cite[Theorems~1 and~2]{FK06}, and the general noninteger theorem
evaluates the exact constant on the scale bounded in \cite{FK12}. Delay moment conditions for FIFO multiserver
queues are studied in \cite{SV} (see also \cite{SW} on multiserver/single-server duality).
Henriksson \cite{Henriksson} gives finite-history formulas and moment criteria for Poisson arrivals, not an
evaluation of the large-delay tail.
Sample-path large deviations for multiple heavy-tailed jumps are developed by Rhee, Blanchet, and Zwart
\cite{RBZ} for scaled random walks and L\'evy processes, rather than stationary multiserver FCFS delay
equivalents at integer load.
We do not claim priority for answering Foss's question, which is answered here only under the gap condition that
Foss does not impose. We also claim no priority for the single-server case \cite{Pakes,Veraverbeke}, the
noninteger two-server cases \cite[Theorems~1 and~2]{FK06}, or the two-server, integer-load-$1$, pure-power case with
$1<\alpha<2$. Our new exact equivalents are as follows. At integer load, under the gap condition, they cover two
servers at $\alpha\ge2$ (including the $3c^2x^{-2}\log x$ law) and at $1<\alpha<2$ beyond the pure-power case,
and all server counts $s\ge 3$. At noninteger load with $s\ge 3$, the remark after \cite[Theorem~7.2]{FK12}
already expected the equivalent. Our new part there is its proof and the constants $C_m$.

\paragraph{Proof structure.}
The full-past bound in Section~\ref{sec:foundation} shows that a large delay needs several exceptional services;
deleting one coordinate per exceptional service leaves a stable or critical queue.
Section~\ref{sec:bounded} evaluates ages of order $x$ by the fluid map.
Section~\ref{sec:critical} controls the finite critical queue, establishing a uniform intermediate-band bound
with separated power error and, for $\alpha<2$ where the largest service is $\Theta_{\PP}(x)$, a spacing and
prefix-sum reduction showing $|kD_N-R_N|=o_{\PP}(x)$.
Section~\ref{sec:long} deletes older jobs and combines rank deletion with a uniform stable envelope to clear
undersized blockers below $(1-\eps)i_j$ by age $\lfloor\eps n/4\rfloor$ while accounting for start delay.
Section~\ref{sec:sum} proves finiteness of $C_{m+1}$ for $p>1$ from prelimit bounded-band bounds (without
circularity) and sums all age ranges without assuming converging scale ratios.
Section~\ref{sec:two} evaluates the two-server constants; there is no appendix, and Section~\ref{sec:verify}
covers the Lean~4 formalization and finite replay.

\input{foundations}
\input{bounded}
\input{critical}
\input{long-ages}
\input{summation}

\section{Verification, code, and disclosure}\label{sec:verify}
The Lean 4 formalization and finite-control replay accompany this paper at
\begin{center}\vspace{-4pt}\small\url{\codeurl}.\vspace{-4pt}\end{center}

\subsection{Lean 4 formalization}
The standalone Lake project in the \texttt{lean/} subdirectory pins Lean~4.32.2 and Mathlib.
Four specification files (\texttt{QueueInput.lean}, \texttt{Fluid.lean}, \texttt{Critical.lean}, and
\texttt{Challenge.lean}) freeze all definitions and the joint statement \texttt{Challenge.frozen} covering
Theorems~\ref{thm:half} and \ref{thm:general} before any proof file is imported.
Thirty-five proof modules assemble \texttt{Solution.answer} of type \texttt{Challenge.frozen}, and
\texttt{InputWitness.lean} exhibits concrete nondegenerate product probability spaces (using
$\mathrm{Uniform}[0,2]$ gaps and Pareto services, a unit-mean variant of the bounded-gap family in Section~1)
satisfying all hypotheses simultaneously. Table~\ref{tab:lean} maps the paper statements to the main Lean
modules and declarations.

\begin{table}[!ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{0.92}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l@{\hspace{4pt}}l@{}}
\toprule
Paper statement & Module and declaration \\
\midrule
Full theorem (Thms.~\ref{thm:half}--\ref{thm:general}) & \texttt{Challenge.frozen}, \texttt{Solution.answer} \\
Empty-past finiteness (Sec.~\ref{sec:foundation}) & \texttt{StationaryLimit.wait\_lt\_top\_ae} \\
Queue recursion (Sec.~\ref{sec:foundation}) & \texttt{StationaryLimit.emptyLimit\_shift\_ae} \\
Shift-invariant delay law (Sec.~\ref{sec:foundation}) & \texttt{StationaryLimit.wait\_shift\_identDistrib} \\
Pathwise step of Lem.~\ref{lem:fluid} & \texttt{FluidPath.runFrom\_fluid\_tendsto} \\
Coarse-mark exclusion (Sec.~\ref{sec:bounded}) & \texttt{CoarseMarks.coarse\_marks\_exclusion\_prob} \\
Noninteger tail (Thm.~\ref{thm:general}) & \texttt{NonintegerTails.nonintegerTails\_proved} \\
Bounded-age limit (Sec.~\ref{sec:bounded}) & \texttt{BoundedAges.integer\_bounded\_ages\_limit} \\
Critical power bound (Lem.~\ref{lem:critical}) & \texttt{CriticalQueue.critical\_power\_bound} \\
Critical band bound (Lem.~\ref{lem:critical}) & \texttt{CriticalQueueBand.critical\_band\_uniform} \\
Critical weak limit (Lem.~\ref{lem:critical}) & \texttt{CriticalQueueLimit.critical\_weak\_limit\_at\_cont} \\
Critical law existence (Sec.~\ref{sec:critical}) & \texttt{CriticalLawStableExist.exists\_criticalLaw\_all} \\
Long-age lower bound (Sec.~\ref{sec:long}) & \texttt{LongAgesLower.long\_ages\_lower} \\
Long-age upper bound (Sec.~\ref{sec:long}) & \texttt{LongAgesUpper.long\_ages\_upper} \\
Finiteness of $C_{m+1}$ (Sec.~\ref{sec:sum}) & \texttt{Summation.fluidCoefficient\_lt\_top\_of\_p\_gt\_one} \\
Integer-load tails (Thm.~\ref{thm:general}) & \texttt{Summation.integerTails\_proved} \\
Thm.~\ref{thm:half} from \ref{thm:general} (Sec.~\ref{sec:two}), & \texttt{HalfLoadBridge.halfLoadTails\_of\_integerTails} \\
\quad given $\E M^2=1$ at $\alpha=2$ & \texttt{CriticalMoments.criticalMoment\_gaussian\_one\_two} \\
Half-load witness at $\alpha=2$ & \texttt{InputWitness.halfLoad\_alpha2\_witness} \\
Witness: $s=2$, $\rho=3/2$, $\alpha=2$ & \texttt{InputWitness.noninteger\_witness} \\
\bottomrule
\end{tabular}
\caption{Paper statements and Lean 4 entries in \texttt{lean/}, formatted as \texttt{Module.declaration}; apart from \texttt{Challenge.frozen} and \texttt{Solution.answer}, declarations live in namespace \texttt{FossHalfLoad}.}
\label{tab:lean}
\end{table}

To check the formalization from the \texttt{lean/} directory, run:
\begin{verbatim}
lake build Challenge Verify InputWitness
\end{verbatim}
Each target can also be built separately in order (\texttt{lake build Challenge} first builds the
frozen specification before any proof file). The target \texttt{Verify} compiles \texttt{Verify.lean},
which checks
\begin{verbatim}
example : Challenge.frozen.{u} := @Solution.answer.{u}
\end{verbatim}
and prints the transitive axioms of \texttt{Solution.answer}; only the standard Lean axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} are used, with no \texttt{sorry},
custom axioms, or overrides. The third target checks the nondegenerate witnesses for half load and
noninteger load.

Two modeling conventions in the formalization should be noted.
First, \texttt{QueueInput.wait} defines the delay as the empty-past supremum. In \texttt{StationaryLimit.lean},
\texttt{wait\_lt\_top\_ae}, \texttt{emptyLimit\_shift\_ae}, and \texttt{wait\_shift\_identDistrib} prove that
this limit is almost surely finite, obeys the Kiefer--Wolfowitz recursion, and is shift-invariant in law,
whereas uniqueness among causal stationary laws is proved analytically in Section~\ref{sec:foundation} and is
not part of \texttt{Challenge.frozen}.
Second, in \texttt{Critical.lean}, the critical limit process is indexed by rational times in $[0,1]$;
for right-continuous paths its supremum has the same law as the continuous-time supremum in Theorem~\ref{thm:half}.

\subsection{Finite replay and research-system disclosure}
The accompanying finite-control package in \texttt{replay/} (also bundled as the archive
\texttt{queue-delay-replay.zip}) uses only the Python standard library. Run
\texttt{python3 -I -B verify.py} in that directory. It tests exact finite path comparisons, forcing
blocks, fluid examples, and closed-form coefficient identities, not the asymptotic probability limits.

Beyond, operated by Nth Research Collective, assisted in developing and checking the proof, formalizing it in
Lean~4, and preparing the manuscript and replay. The author accepts responsibility for the paper.

\end{document}

%% file: foundations.tex
\section{Comparisons for the full past}\label{sec:foundation}
At arrival $i$ of age $i$ (that is, $i$ arrivals before observation), pair service $B_i$ with the following gap $A_i$.
The next workload vector in forward time is
\begin{equation}\label{eq:update}
 w\longmapsto\operatorname{sort}\big((w+B_i e_1-A_i\ind)_+\big),
\end{equation}
where $e_1$ is the first unit vector and $\ind$ is the all-ones vector.
The entries are the times from the observation epoch until each server can start another job.
Sorting preserves coordinatewise inequalities between lists of labeled entries.
Applying this fact to \eqref{eq:update}, with the same inputs in each queue, proves monotonicity and nonexpansion in maximum norm.

\subsection{Rank deletion and total work}
Suppose the full queue has $s$ coordinates and the comparison queue has $r\le s$.
After $s-v$ designated deletions, track the largest $r$ of the lowest $v$ coordinates of the full queue.
Initially $v=s$. At an ordinary arrival, the lowest $v$ updated entries are bounded by the sorted subset
$(w_1+B_i,w_2,\ldots,w_v)$ before subtracting the gap. Write $j=v-r$.
If $j=0$, the subset gives the usual update of the tracked entries.
If $j>0$ and $w_1+B_i<w_{j+1}$, the top $r$ in the subset do not change.
Otherwise these $r$ are $(w_1+B_i,w_{j+2},\ldots,w_v)$ in sorted order.
In either case they lie below the comparison update, which adds $B_i$ to $w_{j+1}$.
At a designated arrival with $v>r$, use the subset $(w_2,\ldots,w_v)$ and decrease $v$ by one.
Its top $r$ are the old comparison list. Apply the gap in both queues.
Thus the single $r$-server queue bounds the tracked entries at every step if it skips designated services.
The same subset argument also permits a comparison queue that drops one coordinate at each deletion.

For another bound, label servers and let $g_j$ be elapsed time at epoch $j$ in forward order.
Each absolute availability, defined as workload plus $g_j$, is nondecreasing.
In particular the least absolute availability is nondecreasing.
If a coordinate was last assigned a job at epoch $i<j$, its workload exceeds the minimum at $j$ by at most that job's size.
Its start time was the minimum absolute availability at $i$, which is no larger than the minimum at $j$.
An unassigned coordinate only runs down, with a floor at zero.
Thus for an empty start, the spread at any epoch is at most the largest service so far.

Let $U_N$ be the total work after $N$ steps on $r$ servers from empty, in forward order with indices $0,\ldots,N-1$.
Put $B_N^*=\max_{i<N} B_i$ and $R_N=\max_{0\le j\le N}\sum_{i=j}^{N-1}(B_i-rA_i)$, including the empty maximum at $N=0$.
The total changes by $B_i-rA_i$ plus a nonnegative floor correction. The correction vanishes if the ending minimum is positive.
At the last zero minimum the total is bounded by $(r-1)B_N^*$, by the last-assignment bound.
Summing from there, or from any suffix for the lower bound, gives
\begin{equation}\label{eq:suffix}
  R_N\le U_N\le R_N+(r-1)B_N^*.
\end{equation}
These comparisons allow zero gaps, zero services, and ties.

\subsection{A uniform envelope for stable queues}
\begin{lemma}\label{lem:envelope}
Fix an integer $r>\rho$, $Q>0$, and $0<c<\min(1,r-\rho)$.
For sufficiently small $\delta>0$, replace $B_i>\delta(x+i)$ by zero.
Outside one event of probability $O(x^{-Q})$, the total work at every age $j\ge0$ is at most $c(x+j)$.
This holds for all empty starts, and for any start at age $h$ with maximum at most $c(x+h)/(2r)$.
The same event permits further replacements by zero. With the original input and $Q>\beta+1$, the error is $O(H(x))$.
\end{lemma}
\begin{proof}
Write $Y_a=B_a\ind_{\{B_a\le\delta(x+a)\}}$ for the truncated service.
For a fixed small $e>0$, we first obtain, for every $i>j\ge0$,
\begin{equation}\label{eq:interval}
 \sum_{a=j+1}^i Y_a\le \rho(i-j)+e(x+i),\qquad
 \sum_{a=j+1}^i A_a\ge i-j-e(x+i).
\end{equation}
For services choose $1<b<\min(2,\alpha)$, so that $\E B^b<\infty$.
With $u=x+i$ and $\theta=L\log(u)/u$, the inequality $e^z-1-z\le C_b z^b e^z$ for $z\ge0$ gives
\[
 \log\E e^{\theta Y_a}\le\theta\rho+C\theta^b u^{L\delta}.
\]
Choose $Le>Q+2$, then $L\delta<b-1$. There are at most $u$ terms, so the sum of remainders is $o(1)$.
The first bound fails on a given interval with probability at most $C u^{-Le}$.
For gaps choose $\lambda>0$ with $\log\E e^{-\lambda A}+\lambda\le e\lambda/2$ using $\E A=1$.
The second bound has failure probability at most $e^{-e\lambda u/2}$ per interval.
Sum each bound over $i>j\ge0$. The result is $O(x^{-Q})$ simultaneously for all intervals.
The service bound still holds after further services are set to zero.

Until the first failure of the work bound, a service at age $i$ starts with delay at most $c(x+i)/r$.
Let $a_0=c/r+\delta+e<1$. At age $j$, any coordinate last assigned such a service is bounded by
\[
 \big(a_0(x+i)-(i-j)\big)_+\le a_0(x+j).
\]
Use the same bound for unassigned initial coordinates, with $i=h$, since $c/(2r)\le c/r+\delta$.
This bound holds through the first alleged failure. If the minimum at that age is zero,
the total is at most $c'(x+j)$ where $c'=\max(c/2,(r-1)a_0)$.
If it is positive, start from the last zero at age $i$ or the initial age if none.
The work there is at most $c'(x+i)$. No step ending afterwards has a floor correction.
Using \eqref{eq:interval}, the total at $j$ is at most
\[
 (c'+(1+r)e)(x+i)-(r-\rho)(i-j)\le c(x+j)
\]
when $e,\delta$ are small enough that $c'+(1+r)e<c$.
This excludes any first failure. With the original input, an additional error is the probability of at least one replacement.
It is at most $\sum_{i\ge1}F(\delta(x+i))=O(H(x))$ by regular variation, as quantified below.
\end{proof}

\paragraph{Stationary law.}
Empty starts at earlier ages give an increasing sequence of vectors at age zero.
Lemma~\ref{lem:envelope} gives an $O(H(x))$ bound for the probability that their supremum exceeds $cx$ in maximum norm.
As $H(x)\to0$, the limit is finite almost surely. Shifting the inputs defines the same limit at each epoch.
Continuity of \eqref{eq:update} gives the stationary recursion.

For uniqueness among causal finite stationary laws on $r>\rho$ servers, choose $a,b>0$ with $b<ra$ and
$\PP(A\ge a)\PP(B\le b)>0$. Such a pair exists since $\E(B-rA)<0$.
On any block with these bounds, the system with gaps $a$, services $b$, and initial coordinates all $K$
dominates every initial vector bounded by $K$. Use raw absolute completion times in that deterministic system.
Its new completion times are nondecreasing. Break ties between equal entries by insertion order.
Replacing the least raw entry and then taking residuals gives \eqref{eq:update}.
All initial entries are removed in the first $r$ steps since each new entry exceeds $K$.
The least raw entry subsequently belongs to the job $r$ steps earlier. Hence the deterministic delays obey
$D_j=(D_{j-r}-(ra-b))_+$. All delays vanish after a finite epoch.
After that epoch, wait until elapsed time exceeds the deterministic maximum at that epoch.
Every later live job in an actual queue started at its own arrival, and all earlier work has ended.
The surviving jobs determine the final sorted workloads, independent of the initial vector.

Drive two causal stationary solutions by the same future input. The probability of disagreement cannot increase.
If it has a positive limit $u$, choose $K$ so that the probability of either maximum exceeding $K$ is less than $u/2$.
At each block start the probability of disagreement with both maxima bounded is at least $u/2$.
The favorable block is independent of that event and couples the pair with a fixed positive probability.
The disagreement probability would decrease by a fixed positive amount at every block, which is impossible.
This proves uniqueness of the stationary law. For this law the maximum has tail $O(H(x))$.

\subsection{The fluid interval}
\begin{lemma}\label{lem:fluid}
For $t>0$, over $tx+o(x)$ ordinary arrivals with initial vector $xw+o_{\PP}(x)$, the terminal vector
divided by $x$ converges in probability to $\Phi_t(w)$. This holds along deterministic converging interval lengths and starting parameters.
Use the number of coordinates of $w$ in \eqref{eq:fluid}. The lemma does not require stability.
\end{lemma}
\begin{proof}
In units of $x$, elapsed time tends to $t$ and the service sum tends to $\rho t$ by the law of large numbers.
The corresponding errors are $o_{\PP}(1)$ uniformly over all prefixes. The largest service is also $o_{\PP}(1)$.
Let $v_x$ be the terminal minimum absolute availability in these units.
For a server with initial value $w_i^{(x)}$, its terminal availability lies between $\max(w_i^{(x)},v_x)$
and that value plus the largest service. The lower bound uses monotonicity. The upper bound uses its last assignment.
If there is no assignment, its availability is just its initial value raised to elapsed time if necessary.
These bounds apply also to every intermediate epoch.

On a subsequence where the input estimates hold and $v_x\to v$, write $G(y)=\sum_i(y-w_i)_+$.
We have $v\ge t$. The service sum and nonnegative floor corrections give $G(v)\ge\rho t$.
If there was no zero minimum after the start, work conservation gives equality.
Otherwise take a further subsequence on which the elapsed time at the last zero minimum tends to $u\in[0,t]$.
The same bounds at that epoch give $G(u)\ge\rho u$, and conservation afterwards gives $G(v)-G(u)=\rho(t-u)$.
If $v>t$ and $u>0$, convexity with $G(0)=0$ gives $G(v)-G(u)\ge \rho(v-u)>\rho(t-u)$, a contradiction.
If $v>t$ and $u=0$, then $G(v)=\rho t$. If $v=t$, then $G(t)\ge\rho t$.
Consequently $v=\max(t,y)$ for the $y$ in \eqref{eq:fluid}. Subtract $t$ from the limiting absolute availabilities.
All subsequences give the same sorted vector. Boundedness of the availabilities follows from the bounds on input and elapsed time.
This proves convergence in probability and does not require independence of the initial vector from the input estimates.
\end{proof}

\subsection{Tail bounds and the critical scale}
For $u$ on compact positive intervals, $F(ux)/F(x)\to u^{-\alpha}$ uniformly by monotonicity and a finite mesh.
At ratio two, iterate the bounds from regular variation. For any $\zeta>0$, the ratio for $u\ge1$
then lies between constant multiples of $u^{-\alpha-\zeta}$ and $u^{-\alpha+\zeta}$ for large $x$.
Inversion gives the bounds for $u\le1$ when $ux$ is large. We use these bounds also for powers of $H$.
In particular, a Riemann sum with the integrable upper bound gives $\sum_{i>n}F(i)\sim H(n)/\beta$.

At integer load put $X=B-kA$. Its mean is zero. By independence, for any $z>0$,
\begin{align*}
 F((1+z)x)\PP(kA\le zx)&\le\PP(X>x)\le F(x),\\
 \PP(X<-x)&\le\PP(A>x/k)=o(F(x)).
\end{align*}
Let $z\downarrow0$ after $x\to\infty$ to get $\PP(X>x)\sim F(x)$.
For $\alpha=2$, the identity
\[
 V(x)=\int_0^x 2u\PP(|X|>u)\,du - x^2\PP(|X|>x)
\]
implies $\liminf V(x)/(x^2F(x))\ge 2\log C-1$ by integrating on $[x/C,x]$ for fixed $C>1$.
Also $V(tx)-V(x)=O_t(x^2F(x))$ for fixed $t>0$, by bounding the truncated second moment between the two endpoints.
It follows that $x^2F(x)=o(V(x))$ and $V$ is slowly varying.
For $\alpha>2$, $V$ increases to the finite positive variance and the same relations hold.
The denominator in \eqref{eq:time-scale} is positive for large $x$ since $X$ has positive unbounded tail.
In all cases $T$ varies regularly with exponent $d$ and $T/x\to\infty$.

%% file: bounded.tex
\section{Bounded service ages}\label{sec:bounded}
Call a job marked at threshold $\delta$ if $B_i>\delta(x+i)$.
For fixed $\delta>0$, the sum of mark probabilities is $O_\delta(H(x))$ by the tail bounds.
The count is finite almost surely. The probability of at least $j$ marks is $O_\delta(H(x)^j)$ by independence and a sum over ordered subsets.

Let $m=s-\lfloor\rho\rfloor$. Pick $Q$ large enough that $x^{-Q}=o(H(x)^{s+2})$.
Use Lemma~\ref{lem:envelope} with $r=s-m+1>\rho$ and $c<1$ to choose a coarse threshold $\delta<1/4$.
Fewer than $m$ coarse marks contribute only $O(x^{-Q})$ to $\PP(D>x)$.
Indeed, delete every coarse mark and pad to $m-1$ deletions if necessary. Start empty before the deletions and compare to one $r$-server queue.
The comparison input has all coarse marks set to zero. The envelope holds for these input-dependent deletions on its simultaneous good event.
The full minimum is then at most the comparison total $cx$. Pass to the stationary limit. The exclusion also holds at any smaller threshold.

\subsection{Integrating prescribed marks}
Take a fixed threshold $\delta'>0$. Prescribe $j$ ordered ages and sizes and sum their product laws over ages.
Scale both ages and sizes by $x$ and divide the measure by $H(x)^j$.
On bounded rectangles the age mesh has spacing $1/x$, and the service tail differences come from $F(xz)/F(x)\to z^{-\alpha}$.
Thus the measure converges on those rectangles to $\prod da_i\,\alpha z_i^{-1-\alpha}dz_i$.
Restrict it to ordered ages and to $z_i>\delta'(1+a_i)$. These restrictions have null boundaries under the limiting measure.
The mass with an age above $K$ is $O_{\delta'}(K^{-\beta/2})$ by summing the tail bound.
On bounded ages the mass with a size above $R$ tends to zero as $R\to\infty$.
This gives convergence of the finite restricted measures. Requiring no additional marks changes the unnormalized mass by
$O_{\delta'}(H(x)^{j+1})$: sum the product weights over the tuple and one additional age.

Given the pinned sizes alone, the vector before the oldest pin has its proper stationary law and is independent of the pins.
Its scaled vector tends to zero in probability. Each pinned gap is $o_{\PP}(x)$.
For any sequence of pinned configurations converging to distinct positive ages and finite positive sizes,
Lemma~\ref{lem:fluid} applies on each ordinary interval. The scaled terminal minimum converges in probability to $f_j(a,z)$.
Away from $f_j=1$ and coincident ages, the convergence of the delay test is uniform on compact sets.
Otherwise there is a sequence of failures with a convergent subsequence, contradicting the preceding sequential convergence.
The map $f_j$ is continuous and homogeneous of degree one under simultaneous scaling of all ages and sizes.
Each ray meets $f_j=1$ at most once, so polar integration gives a null level set.
Remove neighborhoods of the boundary and apply the compact convergence, then use tightness to remove the cutoffs.
This inserts $\ind_{\{f_j>1\}}$ in the limiting integral. The same argument applies to additional restrictions with null boundaries.

At noninteger load take $j=m$. The exclusion of fewer marks and the bound for more marks make both errors $o(H(x)^m)$.
Every sufficiently small fixed threshold gives the same probability limit. Let the threshold decrease to zero and use monotone convergence.
The limit is the finite integral $C_m$ in \eqref{eq:fluid-coeff}.

\subsection{The extra mark at integer load}
At integer load let $n$ be the age of the $m$th oldest coarse mark, when it exists. Fix $L>1$.
On $n\le Lx$, a further mark at a finer threshold $\delta_L\le\delta$ is necessary up to $O(x^{-Q})$.
To see this, suppose that the $m$ oldest coarse marks are the only fine marks. Delete the first $m-1$.
The stable $(k+1)$-server envelope bounds the retained maximum before the job at $n$ by $c(x+n)$.
Then delete at $n$, keeping its gap. Compare the remaining $k$ coordinates with an empty critical queue plus at most $c(x+n)$ per coordinate.
This uses maximum-norm nonexpansion over the remaining $n-1$ inputs. In this interval the service maximum is at most $\delta_L(x+n)$.
The net input of each suffix is bounded by $(1+k)e(x+n)$ using \eqref{eq:interval}.
Equation~\eqref{eq:suffix} bounds the total of the empty-start queue by $((k-1)\delta_L+(1+k)e)(x+n)$.
Choose $c,e,\delta_L$ small enough, with $L$ fixed, for the delay bound to be below $x$.

Apply the integration rule for exactly $m+1$ fine marks, since more marks have negligible mass. This gives
\begin{equation}\label{eq:bounded}
 \frac{\PP(D>x,\ n\le Lx)}{H(x)^{m+1}}\longrightarrow C(L).
\end{equation}
The integral $C(L)$ is \eqref{eq:fluid-coeff} with $j=m+1$, restricted to configurations with at least $m$ coarse marks and
with the $m$th oldest coarse mark of age at most $L$. This follows by removing the fine threshold by monotone convergence.
These extra boundaries are null. Configurations giving $f_{m+1}>1$ with fewer than $m$ coarse marks have zero measure.
Indeed, at each fine threshold their mass in the integration rule is zero by the coarse exclusion with error $O(x^{-Q})$.
Remove the fine threshold. Therefore $C(L)\uparrow C_{m+1}$ without yet claiming finiteness of the last integral.

For positivity in either case start with coincident jumps at one positive age and use $\Phi_0$ equal to the identity.
Make the sizes large enough that the occupied coordinates stay above the others until time zero.
The number of remaining servers is strictly less than $\rho$. Their fluid workloads grow at a positive rate.
If no servers remain, all coordinates instead come from the large jumps. Choose the common age and then the sizes so the final minimum exceeds one.
Split the ages by continuity to get an open set of positive measure. In the integer case take the sizes above the coarse threshold and $L$ larger than the ages.

%% file: critical.tex
\section{The critical queue over a finite interval}\label{sec:critical}
For integer load $k$, start a queue with $k$ servers empty and run it for $N=n-1$ steps.
The missing step is the last designated arrival in the larger queue. Use $D_j$ and $U_j$ for its minimum and total at epoch $j$.
Set $X_i=B_i-kA_i$, $S_{i,j}=\sum_{a=i}^{j-1}X_a$, and $R_j=\max_{0\le i\le j}S_{i,j}$.
Let $P_n(h)=\PP(D_N>hx)$ for $h>0$. This probability depends on $x$ as well as $n$.

\begin{lemma}\label{lem:critical}
Fix $h>0$ and $q>0$. For $x\le n\le T$, for all large $x$,
\begin{equation}\label{eq:power}
 P_n(h)\le C_{h,q}nF(x)+C_{h,q}(n/T)^q.
\end{equation}
For $0<\gamma<h$, along $n/x\to\infty$ and $n/T\to0$,
\begin{equation}\label{eq:single}
 (1-o(1))nF(k(h+\gamma)x)\le P_n(h)
 \le nF(k(h-\gamma)x)+o(nF(x))+C_{h,q}(n/T)^q.
\end{equation}
For each error tolerance $\eta>0$, there are $L_0$ large and $r_0>0$ small so that the lower loss is at most $\eta$
and the upper additive error is at most $\eta nF(x)+C_{h,q}(n/T)^q$ throughout $L_0x\le n\le r_0T$ for all large $x$.
If $n/T\to t\in(0,\infty)$, then $D_N/x$ converges in law to $t^{1/d}M/k$.
\end{lemma}

\subsection{The small-service error}
Put $a=n/T<1$. For $0<\xi<1$ and a large fixed $L$, use
\[
 Y=\max(-x,\min(X,\xi x)),\qquad \theta=Lx^{-1}\log(1/a).
\]
The mean $\E Y$ is at most $\E(-X-x)_+=O(xF(x))$ by tail integration, since $\E X=0$.
The second moment is at most $V(x)+x^2\PP(|X|>x)$, with $V$ defined in \eqref{eq:time-scale} also for $\alpha<2$.
For $\alpha<2$, integrate $2u\PP(|X|>u)$ up to $x$ using an exponent error less than $2-\alpha$.
This gives $\E Y^2=O(x^2 F(x))$. For $\alpha\ge2$, use $x^2F(x)=o(V(x))$.
Thus in both cases $\E Y^2=O(x^2/T)$ and $TF(x)=O(1)$.

For $-\theta x\le z\le\theta\xi x$, the exponential remainder is at most $z^2 e^{\theta\xi x}/2$.
For every $l\le N$ this gives
\[
 l\log\E e^{\theta Y}\le C_L\big(a\log(1/a)+a^{1-L\xi}\log^2(1/a)\big).
\]
When $L\xi<1/2$ the right side is bounded uniformly in $a$.
Apply the maximal inequality to the exponential martingale of the reversed $Y_i$ increments.
If a reversed sum exceeds $khx/2$, the martingale exceeds a constant times $\exp(\theta khx/2)$.
The probability of this event is at most $C_L a^{Lkh/2}$.
On the event that every $B_i\le\xi x$ we have $X_i\le Y_i$.
If also $(k-1)\xi<kh/2$, then $D_N>hx$ forces a reversed sum above $khx/2$ by \eqref{eq:suffix}.
Choose $Lkh/2\ge q$ and then $\xi$ small. The small-service event contributes at most $C_{h,q}(n/T)^q$.
This includes $n=T$ by enlarging the constant. The union bound on larger services proves \eqref{eq:power}.

\subsection{A single large service on the intermediate band}
Suppose $n=o(T)$. Removing $|X_i|>x$ has probability cost $O(nF(x))=o(1)$.
The total removed centering is $O(nxF(x))=o(x)$.
The centered truncated prefix sums have expected squared maximum $O(nx^2/T)$ by the martingale maximal inequality.
Thus all ordinary interval sums are $o_{\PP}(x)$ by differences of prefixes.
The largest ordinary service and gap are $o_{\PP}(x)$, by the union bound at each fixed positive multiple of $x$.
All these estimates hold uniformly after excluding one service at a deterministic position, retaining its independent gap.

Replace that service by $zx$ for fixed $z>0$. Before the replacement the workload is $o_{\PP}(x)$ by \eqref{eq:suffix}.
Just after its gap the scaled sorted vector is $(0,\ldots,0,z)+o_{\PP}(1)$.
If the position leaves at least $\lfloor Cx\rfloor$ ordinary arrivals with $C>z$, apply Lemma~\ref{lem:fluid} over that interval.
On $k$ servers its root is $C+z/k$, so all scaled coordinates tend to $z/k$.
The convergence is uniform over eligible positions. The ordinary inputs after each fixed replacement have the same law, and the initial estimates are uniform.
After the fluid interval the total cannot fall below $zx-o_{\PP}(x)$ by the lower bound on input sums.
The spread stays $o_{\PP}(x)$. In one update it increases at most to the larger of its previous value and the new service.
Therefore all ending minima stay positive with probability tending to one. Conservation then gives total $zx+o_{\PP}(x)$ at $N$.
In particular, the terminal delay divided by $x$ converges to $z/k$.

For the upper bound use $z=k(h-\gamma)$ and take $\xi<z$ in the small-service bound.
A service above $zx$ costs at most $nF(zx)$ by the union bound.
If a service in $(\xi x,zx]$ is eligible for the replacement test, replace it by $zx$ and use monotonicity.
The test exceeds $hx$ with probability $o(1)$ uniformly in its position, independently of the original service there.
Summing these bounds costs $nF(\xi x)o(1)$. The last $O(x)$ positions cost $O(xF(\xi x))=o(nF(x))$.
Add the small-service bound. For the lower bound take $z=k(h+\gamma)$ and replace each designated service above $zx$ by $zx$ in its own test.
Away from the last $O(x)$ positions the test succeeds with probability $1-o(1)$, independently of the original service.
Pair intersections cost $O((nF(zx))^2)=o(nF(x))$. This proves \eqref{eq:single}.

For fixed $h,\gamma,q,\eta$, failure of the uniform band claim would give a sequence with $n/x\to\infty$ and $n/T\to0$.
Indeed choose the factor $L_0$ tending to infinity, the factor $r_0$ tending to zero, and a failing $x$ tending to infinity.
This contradicts \eqref{eq:single}. The constant on the power term does not depend on either band endpoint.
That term stays separate from the error on the one-service probability.

\subsection{Input maxima at the critical time scale}
Now let $n/T\to t>0$. For $\alpha\ge2$, truncate at absolute increment size $x$ and center.
The chance of any removed increment and the total removed mean divided by $x$ are $O(nF(x))=o(1)$.
The centered increments divided by $x$ have total variance tending to $t$ and sum of fourth moments tending to zero.
Below $\eta x$ the normalized fourth moments are bounded by $\eta^2$ times the second moments.
Between $\eta x$ and $x$ the sum is bounded by $n\PP(|X|>\eta x)=o(1)$. Centering adds a vanishing term by the tail-mean bound.

On a fixed mesh, the block sums converge to independent centered normal increments with the corresponding time variances.
Expand characteristic functions to second order. The sum of third absolute moments vanishes by Cauchy--Schwarz.
For $b$ equal blocks, the sum of fourth moments of the block sums is $O(1/b)+o(1)$ by independence.
Apply the fourth-moment maximal inequality within each block and sum these bounds over blocks.
Let $b\to\infty$. Brownian continuity gives the input maximum limit on $[0,t]$.

For $1<\alpha<2$, retain only $|X|>\eta x$ and center.
The count of positive retained jumps is binomial with limiting mean $t\eta^{-\alpha}$, so it converges to a Poisson variable.
Given the count, positions are uniform without replacement and independent of the sizes.
The scaled sizes have limiting tail $(z/\eta)^{-\alpha}$ for $z>\eta$.
The probability of any retained negative jump tends to zero.
The subtracted mean per unit time converges to $\int_\eta^\infty z\alpha z^{-1-\alpha}dz$ by tail integration.
The negative tail contributes zero to this limit. The maximum and minimum converge for the retained process because its limiting jump times are distinct and interior almost surely.

The omitted centered sum has normalized squared maximal expectation with limsup $O_t(\eta^{2-\alpha-\zeta})$ for $0<\zeta<2-\alpha$.
This follows by integrating the truncated second moment up to $\eta x$ and applying the maximal inequality.
The limiting compensated Poisson processes have the same type of bound between two cutoffs, with second moment
$t\int_0^\eta z^2\alpha z^{-1-\alpha}dz$. Thus they converge uniformly in probability on compact intervals as $\eta\downarrow0$.
Choose a sequence of summable maximal errors to obtain a right-continuous version with left limits.
The limit is centered and integrable by $L^2$ convergence of the small-jump differences.
It is not constant because the jumps above one have a nondegenerate compound Poisson law independent of the remaining increments.
The jump intensity and compensation show that time scaling by $t$ has the law of size scaling by $t^{1/\alpha}$.
This constructs the stable process in the theorem and gives the maximum limit and tightness of the range of the input sums.

Reversed increments have the same law as forward increments. In both cases $R_N/x\Rightarrow t^{1/d}M$.

\subsection{From total work to the minimum}
If $\alpha\ge2$, the largest service is $o_{\PP}(x)$ since $nF(x)=o(1)$.
The suffix bound and the spread bound then give $kD_N=R_N+o_{\PP}(x)$.
For $\alpha<2$, the largest service is only $O_{\PP}(x)$.
The maximum total over every epoch is also $O_{\PP}(x)$ by \eqref{eq:suffix} and tightness of the input range.
Fix $K$ and restrict to totals at most $Kx$ throughout. The probability of violating this restriction can be made arbitrarily small.

Fix $C>2K+2$, put $l=\lfloor Cx\rfloor$, and call services above $\eta x$ large. For each fixed $\eta>0$ the following conditions hold with probability tending to one.
\begin{enumerate}
 \item Each interval of $l$ gaps lasts more than $Kx$. A negative exponential bound and a union bound give failure probability $O(ne^{-c_0x})$ for $c_0>0$.
 \item No two large services are within $2l$ arrivals, and none is in the last $2l$ arrivals. The failure probabilities are $O(nlF(\eta x)^2)$ and $O(lF(\eta x))$.
 \item At each large service $i$, all sums $S_{i,j}$ with $1\le j-i\le l$ equal $B_i+o_{\PP}(x)$ uniformly over these positions.
\end{enumerate}
The bounds in item 2 vanish since $n=O(T)$, $x/T\to0$, and $TF(\eta x)\to\eta^{-\alpha}$.
For item 3 and any fixed error tolerance, use the union bound over positions weighted by $F(\eta x)$.
The gap $A_i$ and the next $l$ ordinary prefix sums are independent of $B_i$.
Their maximum divided by $x$ tends to zero in probability by integrability and the uniform law of large numbers.
Since $nF(\eta x)$ stays bounded, this proves the uniform assertion without conditioning on the other good events.

On the restricted event, a coordinate positive at epoch $j$ whose last assignment was at $i<j$ must have $j-i\le l$.
Otherwise at least $l$ gaps after epoch $i+1$ have elapsed without a new assignment.
At $i+1$, after the assigned job's own gap, the coordinate was at most $Kx$, so item 1 makes it empty at $j$.
At the last zero minimum $j\le N$, we have $U_N=U_j+S_{j,N}$.
Every coordinate that last received an ordinary service is at most $\eta x$ at that zero.
At most one positive coordinate last received a large service, by item 2 and the age bound.
If there is no such coordinate, then $U_N\le R_N+k\eta x$.
If there is one from position $i$, its residual at $j$ is at most $B_i$ by the last-assignment bound.
Item 3 supplies $S_{i,j}=B_i+o_{\PP}(x)$. Use the suffix from $i$ rather than the suffix from $j$ to obtain
\[
 U_N\le B_i+k\eta x+S_{j,N}\le R_N+k\eta x+o_{\PP}(x).
\]
At $N$ no positive coordinate has a large last assignment by items 1 and 2.
Its spread is therefore at most $\eta x$. Combining the two comparisons gives $|kD_N-R_N|\le 2k\eta x+o_{\PP}(x)$ on the restricted event.
Choose $K$ large and then $\eta$ small to make the normalized error arbitrarily small in probability.
This proves the last assertion of Lemma~\ref{lem:critical}.

%% file: long-ages.tex
\section{Long blockages and their converse}\label{sec:long}
For $h>0$ define
\[
 S_L(h)=\sum_{n>Lx}\frac{H(n)^m}{n}P_n(h).
\]
Let $\mathcal D_L$ be the event $\{D>x,\ n>Lx\}$, where $n$ is the age of the $m$th oldest coarse mark.
For fixed $0<\eps<1/4$ and $K>2$, take $L$ large enough depending on $\eps$. As $x\to\infty$,
\begin{align}
 \PP(\mathcal D_L)&\ge
  (b_m(1+\eps)^{-m\alpha}+o(1))S_L(1)
   -O_{\eps,\delta}(H(Lx)^{m+1}),\tag{L}\label{eq:long-lower}\\
 \PP(\mathcal D_L)&\le
  (b_m(1-\eps)^{-m\alpha}+O_\delta(K^{-\beta/2})+o(1))S_L(1-\eps)\nonumber\\
 &\quad+O_{\eps,\delta,K}\big(H(Lx)^mH(x)+H(Lx)^{m+1}\big).\tag{U}\label{eq:long-upper}
\end{align}
The constants in the additive errors are independent of $L$ above its fixed lower bound.

\subsection{Weights of ordered ages}
Fix ages $i_1>\cdots>i_m=n$. Prescribe the services at these ages and leave all other inputs ordinary.
For a fixed $a>0$, the total mass at $n$ with each prescribed size greater than $ai_j$ is
\begin{equation}\label{eq:weight}
 F(an)\sum_{i_1>\cdots>i_{m-1}>n}\prod_{j<m}F(ai_j)
  =(b_ma^{-m\alpha}+o(1))\frac{H(n)^m}{n}.
\end{equation}
The sum is one if $m=1$. Otherwise expand the $(m-1)$st power of $\sum_{i>n}F(ai)$.
Repeated indices lose at most a constant times the ratio of the largest summand to the sum, which is $O(1/n)$.
Distinct indices count each ordered subset $(m-1)!$ times.
Use $\sum_{i>n}F(ai)\sim a^{-\alpha}H(n)/\beta$ and $F(an)\sim a^{-\alpha}F(n)$.
The error tends to zero uniformly for $n>Lx$.
For the coarse threshold the mass is $O_\delta(H(n)^m/n)$, since $F(\delta(x+i))\le F(\delta i)$.
If $i_1>Kn$, bound one tail sum by its part above $Kn$. This gains $O(K^{-\beta/2})$ by the tail bounds.
For $m=1$ this part is empty. The same bounds give $\sum_{n>y}H(n)^j/n=O(H(y)^j)$ for each fixed $j>0$.

\subsection{Lower bound for services that persist}
Require $B_{i_j}>(1+\eps)i_j$ at each prescribed age. These jobs are coarse marks for $L>1$.
The elapsed gap sum from age $i_j$ to observation exceeds $(1+\eps/2)i_j$ with probability $O_\eps(H(i_j))$.
For this upper deviation, first truncate gaps above a small fixed multiple of $i_j$ at cost $O(H(i_j))$.
The gap tail has a finite moment of order $b$ for $1<b<\min(2,\alpha)$.
Use the positive exponential argument of Lemma~\ref{lem:envelope} with horizon $i_j$ and a truncation small enough to make the power error $o(H(i_j))$.
The union of bad gap events costs $O_\eps(H(n))$ conditional on the prescribed services.
Outside these events all prescribed services last beyond observation by more than $x$ if $L>2/\eps$.

For the comparison, start empty before the oldest prescribed job and erase ordinary services through the last prescribed job.
The prescribed jobs start at once on distinct servers because the earlier ones remain positive and there is a free server.
Just after the gap at $n$, start the critical queue empty on the $k$ free servers.
The free servers follow this queue until an assignment first reuses one of the occupied servers.
At such a reuse the least absolute availability is already beyond observation time plus $x$.
It does not decrease. Thus if the critical queue ends with minimum above $x$, the full minimum also exceeds $x$.
Monotonicity restores the erased services and the initial state.

The critical suffix uses ages $n-1,\ldots,1$, with its ordinary distribution conditional only on the prescribed sizes.
Do not condition it on the good gap event. Subtract the bad gap probability instead.
An extra coarse mark older than $n$ and outside the tuple costs another $O_\delta(H(n))$ conditionally.
Remove those events to make the prescribed tuple the oldest one, so that distinct tuples describe disjoint events.
Keep all younger inputs, including younger marks. Use \eqref{eq:weight} and sum over $n>Lx$ to obtain \eqref{eq:long-lower}.

\subsection{Upper bound and the undersized service}
For every tuple, delete the oldest $m-1$ jobs before age $n$.
The resulting comparison uses $k+1$ servers. Restore the deleted services with independent ordinary copies for an upper bound.
Their gaps retain their ordinary law. This comparison passes to the stationary limit from empty starts before the tuple.
The maximum of the smallest $k+1$ full coordinates at $n$ exceeds $\eps x$ with conditional probability $O_\eps(H(x))$ by Lemma~\ref{lem:envelope}.
Delete once more at $n$, retaining the gap. On the good initial event the retained $k$ coordinates are at most $\eps x$ each at age $n-1$.
By nonexpansion the conditional chance of $D>x$ is at most $P_n(1-\eps)+O_\eps(H(x))$.
Use this bound if $i_1>Kn$ or if every prescribed service exceeds $(1-\eps)i_j$.
For an upper bound we can drop the condition that the tuple lists the oldest coarse marks.

It remains to consider $i_1\le Kn$ with some size at most $(1-\eps)i_j$.
Set $h_0=\lfloor\eps n/4\rfloor$ and fix small $\eta>0$.
The following estimates hold except on an event of conditional probability $O_{\eps,K,\eta}(H(n))$:
\begin{itemize}
 \item The maximum before the oldest prescribed job and all ordinary services up to observation are at most $\eta n$.
 \item Over every subinterval of length $l$, the gap sum is at least $l-\eta n$ and the ordinary service sum is at most $kl+\eta n$.
\end{itemize}
The initial maximum bound uses stationarity and the past's independence from the prescribed services.
For the interval bounds, first exclude ordinary services above $\delta'n$ with $\delta'\le\eta$. This costs $O_{K,\delta'}(H(n))$.
Apply the service exponential bound with parameter $L'\log(n)/n$.
There are at most $Kn$ terms in each interval, so the remainder in its exponent is $o(1)$ if $L'\delta'<b-1$.
Choose $L'\eta>Q+2$ and sum over $O_K(n^2)$ intervals. The failure probability is $O(n^{-Q})$.
Zero services at prescribed positions satisfy the same bound. For gaps take $\lambda>0$ with
$\log\E e^{-\lambda A}+\lambda<\lambda\eta/(2K)$ and sum the negative exponential bound over intervals.
Take $Q>\beta+1$ to absorb the two power and exponential errors.

Compare throughout to $k$ servers, deleting one coordinate at every prescribed job.
The comparison from empty has total work at most $2k\eta n$ by \eqref{eq:suffix}:
the service maximum is $\eta n$, and the net input over each interval is at most $(1+k)\eta n$.
The initial offset is at most $\eta n$ per coordinate. Thus the full minimum before each assignment is at most $3\eta n$.

At age $h_0$, a coordinate last assigned an ordinary job is at most $4\eta n$.
An unassigned coordinate is at most $\eta n$. If the undersized prescribed job is still the last assignment on its coordinate, its residual is at most
\[
 \big(3\eta n+(1-\eps)i_j-(i_j-h_0-\eta n)\big)_+
 \le (4\eta n-3\eps n/4)_+=0
\]
for small enough $\eta$. The first term includes the start delay, which cannot be neglected.
Only the other $m-1$ prescribed jobs can leave coordinates above $4\eta n$.
The smallest $k+1$ coordinates therefore have maximum at most $4\eta n$.
For large $n$ we have $h_0\ge\eps n/8$. Fix $c<1$ allowed in Lemma~\ref{lem:envelope}, and take $\eta$ small enough that
$4\eta n\le c(x+h_0)/(2(k+1))$. Compare the smallest $k+1$ coordinates to a stable queue for the remaining ordinary interval.
The untruncated envelope bounds the chance of a delay above $x$ by an additional $O(H(x))$.
Its good event is valid for all initial vectors in this bound. Thus we use a union of bad events, with no conditional statement about the later inputs.

The conditional probability for the undersized case is $O_{\eps,K}(H(n)+H(x))$, uniformly in the other sizes.
Multiply by its coarse weight and sum over $n>Lx$.
For the other two cases use the preceding bound by $P_n(1-\eps)$ and the weights from \eqref{eq:weight}.
This gives \eqref{eq:long-upper}. Each estimate is termwise in $n$, so it also bounds the contribution on any sub-band of $n>Lx$.

%% file: summation.tex
\section{Summation over the age ranges}\label{sec:sum}
Write $B_0=H(x)^{m+1}$ and $B_1=H(T)^m$. At integer load $B_0$ is the scale for bounded ages.
We first estimate $S_L(h)$, then use the long-age bounds and the fluid limit to recover the delay probability.

\subsection{Critical ages and the power error}
For fixed $0<r<1$, the part of $S_L(h)$ with $n\ge rT$, divided by $B_1$, converges to
\begin{equation}\label{eq:kr}
 K_r(h)=\int_r^\infty t^{-p-1}\PP(t^{1/d}M>kh)\,dt.
\end{equation}
Use step functions on a mesh of width $1/T$. For $n/T\to t$, the tail ratio factor tends to $t^{-p}$,
and the probability factor converges by Lemma~\ref{lem:critical} at all but countably many $t$ giving threshold atoms.
The ratio bounds give an integrable majorant $Ct^{-p-1+\zeta}$ at infinity for $0<\zeta<p$.
They give a bounded majorant on compact subsets of $[r,\infty)$.

If $p<1$, then $\alpha<2$ and $TF(x)=1$. Apply \eqref{eq:power} along $n/T\to t$ to bound the limiting probability at zero by $O_h(t)$.
The bound applies even at a threshold atom since the event $\{t^{1/d}M>kh\}$ is open.
Thus $K_0(h)$ is finite in this case. If $\alpha\ge2$, Brownian reflection gives $M$ the law of an absolute standard normal,
and $K_0(h)$ is finite for every $p>0$. In these cases nonnegative integration gives
\begin{equation}\label{eq:kzero}
 K_0(h)=\frac{1}{p}\E[(M/(kh))^{dp}].
\end{equation}
For each realized $M>0$, the inner integral is over $t>(kh/M)^d$. If $M=0$, it contributes zero.
Both suprema have positive probability of being positive. For the stable process use the integrable centered nonconstant terminal variable.

For $Lx<n<rT$, \eqref{eq:power} bounds the sum by
\begin{equation}\label{eq:bandbound}
 C_hF(x)\sum_{Lx<n<rT}H(n)^m+C_h B_1r^{q-p-\zeta},\qquad q>p+1,\quad 0<\zeta<1.
\end{equation}
For the second term use $H(n)^m/H(T)^m\le C(n/T)^{-p-\zeta}$ and sum with mesh $1/T$.
In the first term we can use the integral with endpoints extended by one unit.
Indeed $H(u)/H(\lfloor u\rfloor)\to1$ uniformly as $u\to\infty$ by the compact ratio bound.

\subsection{The age sums in the three regimes}
\paragraph{Below the transition.}
If $p<1$, then $B_0=o(B_1)$ because $(p+\beta)-\alpha p=\beta(1-p)>0$.
Take $0<\zeta<1-p$ in \eqref{eq:bandbound}. The service term there is at most
$C_h F(x)T H(T)^m r^{1-p-\zeta}=C_hB_1r^{1-p-\zeta}$ by the small-ratio bound.
Thus \eqref{eq:kr} gives $S_L(h)/B_1\to K_0(h)$ by taking $r\downarrow0$.

\paragraph{Above the transition.}
For $p>1$, the service term in \eqref{eq:bandbound} is at most $C_hB_0 L^{1-p+\zeta}$ for $0<\zeta<p-1$.
We first use this bound to prove finiteness of $C_{m+1}$. Fix $\eps,K$ and $L_0$ large enough for \eqref{eq:long-upper}.
Apply its termwise proof to $L_0x<n\le Lx$ for fixed $L>L_0$.
The service term is bounded by $C B_0 L_0^{1-p+\zeta}$ independently of $L$.
On this bounded band the power term is $O_L(H(x)^m(x/T)^q)=o(B_0)$ if $q(d-1)>\beta$.
The other additive errors are $O(B_0)$ independently of $L$ since they can be summed from $L_0x$.
Divide by $B_0$ and let $x\to\infty$. By \eqref{eq:bounded} this bounds $C(L)-C(L_0)$ independently of $L$.
Therefore $C(L)\uparrow C_{m+1}<\infty$. Positivity was proved in Section~\ref{sec:bounded}.

For the final sum, \eqref{eq:bandbound} gives an error at most $C_h B_0L^{1-p+\zeta}+C_h B_1r^{q-p-\zeta}$ below $rT$.
If $m>1$, then $B_1=o(B_0)$ because $dp>p+\beta$. For $d=\alpha$ the difference is $\beta(p-1)$.
For $d=2$ it is $(m-1)\beta$. The part above $rT$ is negligible relative to $B_0$ for each fixed $r$ by \eqref{eq:kr}.
This does not use a stable moment of order $dp$.
If $m=1$, then $\alpha>2$ and the part above $rT$ contributes $B_1 K_r(h)+o(B_1)$.
In units of $B_0+B_1$, let $L\to\infty$ and $r\downarrow0$. The two error terms vanish and $K_r(h)\to K_0(h)$.

\paragraph{At the transition.}
For $p=1$, put $G=\int_x^T H(u)^m\,du$. Both $xH(x)^m$ and $TH(T)^m$ are $o(G)$.
To prove this, fix $A>1$. The integrals over $[x,Ax]$ and $[T/A,T]$ divided by their respective endpoint scales tend to $\log A$.
The intervals lie in $[x,T]$ for large $x$ because $T/x\to\infty$. Use the uniform ratio limit for $H^m$, of index $-1$.
Let $A\to\infty$. This proves the two endpoint bounds. In particular $B_0=o(F(x)G)$.
If $m>1$, then $\alpha<2$ and $B_1=F(x)TH(T)^m=o(F(x)G)$.

For fixed $L,r$, the integral over $[x,Lx]$ is $O_L(xH(x)^m)$.
The integral over $[rT,T]$ is $O_r(TH(T)^m)$.
The intermediate band still integrates to $(1+o(1))G$.
For a fixed squeeze $0<\gamma<h$ and loss tolerance $\eta>0$, choose $L$ large and $r$ small as in Lemma~\ref{lem:critical}.
Then take $x\to\infty$. The lower bound for the intermediate contribution is
\[
 (1-\eta)F(k(h+\gamma)x)(1+o(1))G.
\]
The upper bound is
\[
 \big(F(k(h-\gamma)x)+\eta F(x)\big)(1+o(1))G+O(B_1r^{q-1-\zeta}).
\]
The power error remains separate. Normalize by $F(x)G+B_1$.
For $m>1$ the long end $n\ge rT$ is negligible for fixed $r$.
For $m=1$ retain $B_1K_r(h)$ and take $r\downarrow0$ to get $K_0(h)$.
Let $\eta,\gamma\downarrow0$. The intermediate term is $F(khx)G$ up to arbitrarily small normalized error.

\subsection{The final comparison}
Put $W=F(kx)G$ in the rows that use $G$. Summarize the preceding estimates as follows:
\begingroup
\renewcommand{\arraystretch}{1.4}
\[
\begin{array}{c|c|c}
 \text{regime} & A_x & Q_x(h)\\ \hline
 p<1 & B_1 & K_0(h)B_1\\
 p=1,\ m>1 & W & h^{-\alpha}W\\
 p=1,\ m=1 & W+B_1 & h^{-\alpha}W+K_0(h)B_1\\
 p>1,\ m>1 & B_0 & 0\\
 p>1,\ m=1 & B_0+B_1 & K_0(h)B_1
\end{array}
\]
\endgroup
For each row $B_0/A_x$ and $B_1/A_x$ are bounded. For fixed $h>0$ the band estimates give
\[
 \lim_{L\to\infty}\limsup_{x\to\infty}\frac{|S_L(h)-Q_x(h)|}{A_x}=0.
\]
For the intermediate row with $m=1$ this uses both scales. The limits in $L$ and $r$ use fixed squeeze and loss tolerance first.
For all larger $L$ and smaller fixed $r$, the same uniform band bound holds. Then remove the power error and the squeeze.
No ratio of two leading terms needs to converge.

Apply \eqref{eq:long-lower} and \eqref{eq:long-upper} with $\eps,K$ fixed.
Take $x\to\infty$ first and $L\to\infty$ second. The additive errors, divided by $B_0$, are bounded in the limit by
$O_{\eps,\delta,K}(L^{-p}+L^{-p-\beta})$, since $H(Lx)/H(x)\to L^{-\beta}$.
They vanish in units of $A_x$. The bounded-age part gives $C_{m+1}B_0$ when $p>1$.
For $p\le1$ it is negligible since $C(L)$ is finite for fixed $L$ and $B_0=o(A_x)$.
The probability of a large delay with fewer than $m$ coarse marks is also negligible by Section~\ref{sec:bounded}.

Now let $K\to\infty$ and $\eps\downarrow0$. The long-age factors $(1\pm\eps)^{-m\alpha}$ tend to one.
Also $Q_x(1-\eps)-Q_x(1)=o(A_x)$ in this limit since the factors in $Q_x$ are powers of $h$.
Thus the tail equals $b_mQ_x(1)$ plus the bounded-age term when used, with error $o(A_x)$.
The used coefficients are positive and finite, so this additive estimate gives \eqref{eq:general-equivalent}.

\section{Evaluation at two-server half load}\label{sec:two}
Here $m=k=b_m=1$. For $1<\alpha<2$, substitute $p=\beta$ and $d=\alpha$ into $J$.
For $\alpha>2$, we calculate $C_2$. Let $a>b$ be the ages and $u,v$ the sizes.
At the younger assignment the older job leaves $w=(u-a+b)_+$ on one server.
Equation~\eqref{eq:fluid} gives a terminal minimum above one precisely when
\[
 (b+1-w)_++(b+1-v)_+<b.
\]
This is equivalent to $w>1$, $v>1$, and $b<w+v-2$.
Integrate over $a-b$ at fixed $w>1$ to get $w^{-\alpha}\,dw$.
Then integrate over $b$ to obtain
\[
 C_2=\int_1^\infty\!\int_1^\infty w^{-\alpha}\alpha v^{-1-\alpha}(w+v-2)\,dv\,dw
     =\frac{1}{\beta(\beta-1)}+\frac{1}{\beta^2}.
\]
The contributions from $w-1$ and $v-1$ give the two fractions. This yields the case $\alpha>2$ in Theorem~\ref{thm:half}.

For $\alpha=2$, $p=1$ and $\E M^2=1$. Hence $J=H(T)$ and the intermediate term is $F(x)\int_x^T uF(u)\,du$.
If $F(x)\sim cx^{-2}$, the truncated second moment satisfies $V(x)\sim2c\log x$.
Thus $T\sim x^2/(2c\log x)$, and
\begin{align*}
 F(x)\int_x^T uF(u)\,du&\sim c^2x^{-2}\log(T/x)\sim c^2x^{-2}\log x,\\
 H(T)&\sim c/T\sim 2c^2x^{-2}\log x.
\end{align*}
The tail equivalent for $F(u)$ holds uniformly for $u\ge x$ in this calculation.
Adding the two terms proves \eqref{eq:quadratic} and completes Theorem~\ref{thm:half}.